\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools}
\usepackage[margin=28mm,top=26mm,bottom=27mm,headheight=14pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{microtype,enumitem,fancyhdr,needspace,xcolor}
\definecolor{ink}{RGB}{20,64,83}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Bounded-Round Combinatorial Search with Structured Witnesses},
pdfauthor={Wei Wang},pdfsubject={Combinatorial search, group testing and regular bipartite graphs},
bookmarksnumbered=true]{hyperref}
\setlist[enumerate]{leftmargin=2em,topsep=4pt,itemsep=3pt}
\setlist[itemize]{leftmargin=1.5em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\newtheorem{example}[lemma]{Example}
\newcommand{\R}{\mathcal R}
\newcommand{\HH}{\mathcal H}
\newcommand{\ceil}[1]{\left\lceil#1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor#1\right\rfloor}
\newcommand{\eps}{\varepsilon}
\newcommand{\lgthree}{\log_3}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hx}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon #1}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Bounded-Round Combinatorial Search\\[4pt]
with Structured Witnesses\par}
\vspace{6pt}
{\large Wei Wang\par}
\vspace{3pt}
{\small Zhejiang University \enspace\textperiodcentered\enspace
\href{mailto:frozen2863@zju.edu.cn}{\nolinkurl{frozen2863@zju.edu.cn}}\par}
\vspace{3pt}
{\small 4 January 2027\par}
\end{center}
\begin{abstract}
A set of marked points contains a member of a given family $\R$
of $h$-element sets. Extra marks are unrestricted. A separate block has
$m^t$ points. In $t$ rounds of simultaneous intersection tests we seek
$h+1$ distinct marks or a certificate of insufficiency. For fixed $t\ge2$ and $h$,
with $O(m^{t-1})$ points outside the block, we prove a worst-case lower
bound of $tm+\lgthree|\R|-O(1)$ tests. A common labeling of the witnesses
gives matching upper bounds for disjoint witnesses and for Cartesian
products. When the witnesses are the edges of a $d$-regular bipartite
graph with $n$ vertices per side, the optimum for $t\ge3$ is
$tm+\lgthree(nd)+O(1)$ uniformly in the degree. In two rounds the
excess over $2m+\lgthree(nd)$ is at most $O(\sqrt{1+\ln d})$.
Some regular graphs force an excess of order $\sqrt{\ln d}$ if the
first batch uses a partition of the block, with each test taking at most
one whole part apart from a bounded number of unions of parts. The final
batch is unrestricted. We also bound the maximum size of a batch.
All results hold both with and without a guaranteed mark in the block.
\end{abstract}

\section{Introduction}\label{sec:intro}
There are $m$ pairs $\{a_i,b_i\}$ and a separate block of $m^2$ points.
At least one pair is fully marked. Any number of additional points may
be marked. A test asks whether a given set contains a mark. How many
tests, in two rounds, suffice to find three distinct marks or report that
fewer exist?

The prior information seems to save one index. Yet finding a marked
$a_i$ need not give its partner. For example, the three marks
$a_1,a_2,b_2$ would make that inference false at $i=1$. One can instead
test both ends of each selected index together. If all marked points
among the pairs have the same index, both ends are known. If two
indices occur, the promised pair and a point of a different index give
three marks. We will make this distinction using tests that also search
the large block. The optimal total number is
\[
                 2m+\lgthree m+O(1).
\]
The same principle applies when many witnesses overlap, provided one
can control which points must survive a partial decoding.

\subsection{Model and results}
Let $V$ and $C$ be disjoint finite sets. The \emph{internal} set $V$
carries a nonempty family $\R$ of distinct $h$-element subsets,
called witnesses. The \emph{external} block $C$ has $m^t$ points.
An input $E\subseteq V\cup C$ contains at least one $x\in\R$.
In the positive version we also require $E\cap C\ne\varnothing$.
In the other version $C$ may be empty of marks. Points of $V$ outside
$\bigcup\R$ are allowed.

A deterministic strategy chooses all tests of a round before seeing
any of their answers. A test $Q$ returns $1$ if $Q\cap E\ne\varnothing$,
and $0$ otherwise. With at most $t$ rounds the strategy must return
$h+1$ distinct members of $E$ or correctly report $|E|<h+1$.
Several outputs may come from the same region. Every output must be
valid for \emph{all} inputs with that transcript.

Write $M_t(\R,m)$ for the minimum worst-case total number of tests and
$K_t(\R,m)$ for the minimum worst-case size of the largest batch.
The choice of external promise will be clear, and every result applies
to either promise. We suppress $V$ in this notation. Throughout,
$t\ge2$, $h\ge1$ and $D\ge1$ are fixed,
\[
           |V|\le Dm^{t-1},\qquad N=|\R|,\qquad m\longrightarrow\infty .
\]
We take $m$ integral. We use $\log$ for
$\log_3$ and $\ln$ for the natural logarithm. All bounds are uniform in
the family. Constants may depend on $t,h,D$ and on fixed parameters
explicitly stated. A single strategy realizes each pair of upper bounds.

\begin{theorem}[One further mark]\label{th:base}
For every family of witnesses,
\[
 M_t(\R,m)\ge tm+\lgthree|\R|-O(1),\qquad
 K_t(\R,m)\ge m+\frac1t\lgthree|\R|-O(1).
\]
Both are equalities up to a bounded error if the witnesses are pairwise
disjoint or if $\R$ is the full Cartesian product of disjoint coordinate
sets, interpreted as sets of $h$ points. More generally the same holds
under the labeling criterion in Theorem~\ref{th:label} when the product
of the label counts is $O(|\R|)$.
\end{theorem}

For a simple $d$-regular bipartite graph on $n$ vertices on each side
we take the $nd$ edges as witnesses. Thus the task is to find three
marks. We assume $1\le d\le n$. Isolated points added outside the
graph need not be coded.

\begin{theorem}[Regular bipartite graphs]\label{th:regular}
If $t\ge3$, then uniformly in $n$ and $d$,
\[
 M_t(\R,m)=tm+\lgthree(nd)+O(1),\qquad
 K_t(\R,m)=m+\frac1t\lgthree(nd)+O(1).
\]
For $t=2$,
\begin{align*}
 M_2(\R,m)&=2m+\lgthree(nd)+O\bigl(\sqrt{1+\ln d}\bigr),\\
 K_2(\R,m)&=m+\tfrac12\lgthree(nd)+O\bigl(\sqrt{1+\ln d}\bigr).
\end{align*}
\end{theorem}

Our two-round construction partitions $C$ into disjoint groups.
Each first-round test uses one whole group, or no external points,
apart from a few tests on unions of whole groups. The internal parts
of the tests can vary arbitrarily.

\begin{definition}\label{def:partition}
A first batch \emph{respects a partition with $c$ exceptions} if there
is a partition of $C$ such that every external trace $Q\cap C$ is a
union of parts and at most $c$ tests use more than one part.
A part can occur in arbitrarily many tests.
\end{definition}

\begin{theorem}[A two-round obstruction]\label{th:obstruction}
For each fixed integer $c\ge0$ and all sufficiently large $d$, put
$n=m=d^2$ and take $D=2$. There is a simple $d$-regular bipartite graph with $n$
vertices on each side such that every two-round strategy whose first
batch respects a partition with $c$ exceptions has worst-case total at least
\[
               2m+\lgthree(nd)+\Omega_c(\sqrt{\ln d}).
\]
Its worst-case peak is at least
$m+\tfrac12\lgthree(nd)+\Omega_c(\sqrt{\ln d})$.
There is no restriction on its second batch.
\end{theorem}

Our two-round upper bound uses at most three exceptional unions. Thus
for each fixed $c\ge3$ the order of the worst excess in this class is
sharp. Theorem~\ref{th:obstruction} leaves open whether unrestricted
overlaps can reduce the excess to a constant.

\subsection{Relation to earlier work}
Katona~\cite[Theorem 3.9 in the author manuscript]{kat} determined the two-round cost of finding one excellent
element or certifying absence. Gerbner and Vizer~\cite[Theorems 1 and 2 in the preprint]{gv} treated
bounded rounds, obtaining $tn^{1/t}+O_t(1)$ for one target among $n$
points and bounds for several targets. Bshouty and
Haddad-Zaknoon~\cite{bh} study partial detection under different
assumptions about the number of defectives. Bshouty~\cite{scale}
studies randomized nonadaptive partial detection with constant success
probability. Our strategies are deterministic and must succeed on
every admissible input.

One can express side information through a family of possible
contaminated sets, as in Gonen, Langberg and Sprintson~\cite{gls}
and the few-stage work of De Bonis~\cite{db1,db2}. Nikpey, Sarkar
and Saeedi Bidokhti~\cite{nikpey} place a probability distribution on
the hyperedges. Idalino and Moura~\cite{im} study cover-free families
adapted to hypergraphs. In our problem the small sets in $\R$ are
witnesses that the marks must \emph{contain}. One could encode the
admissible internal inputs as the entire upward closure of $\R$.
We need only a prescribed number of true points, and the lower bound
depends on the number of minimal witnesses.

For the problem without a witness promise, \cite{first} gives the
leading constant for several targets. The results in \cite{two,three}
give bounded-error second terms for two targets in bounded rounds
and for fixed numbers of targets in three rounds. The use of two
tests sharing an outside group to read a ternary symbol already
appears in \cite{two}. Handling several marks that imitate a single
word is also important in \cite{three}. We use a nonzero-count check
and retain every point needed to justify an extra mark. In our
lower bound, a family of surviving witnesses can have arbitrary
correlations. No conditional independence is assumed.

The neighborhood color condition used below is related to frugal
coloring~\cite{hind,molloy,chuet}. We color only one side and allow the
multiplicity bound in each opposite neighborhood to grow with the degree.
With disjoint palettes and at most one edge per color pair, the condition
in Example~\ref{ex:pairs} is a form of harmonious coloring~\cite{harm}.
The estimates needed here follow directly from the symmetric local
lemma, which we prove in the form used. We also give the needed
sunflower bound. No earlier search bound is required in our proofs.

\section{Two rounds for a matching}\label{sec:match}

We give the two-round strategy for the opening example first. It
shows how to search for an external point while reading one index.
The lower bound will follow from Section~\ref{sec:lower}.

Let $q=\ceil{\log m}$ and $s=m+\ceil{q/2}$. Give each index a distinct
word of length $q$ on $\{0,+,-\}$. A test on a set of indices includes
both endpoints of every index in the set. Call an index \emph{present}
if at least one of its points is marked. The weight of a word is its
number of nonzero positions.

\paragraph{First batch.}
Divide the indices as evenly as possible into twelve parts and test
each part. At each position test the indices with sign $+$ and the
indices with sign $-$ separately, adjoining the \emph{same} external
group to both tests. For each weight $w=0,\ldots,q-1$, test the indices
of that weight together with a fresh external group. Also test the union
of the weight groups alone. All groups for the $q$ positions and $q$
weights are mutually disjoint. Test the remaining external points in
ordinary groups of size at most $s$.

For the group at position $k+1$ use capacity $s-U_k$, and for every
weight group use capacity $s-U_q$, where
\[
 U_k=2\min\bigl\{\ceil{m/12},\,2^k3^{q-k}\bigr\}
 \quad(0\le k\le q).
\]
For sufficiently large $m$ the capacities are positive and we can
fill all $2q$ special groups. All tests just described are fixed
before any answers are seen.

\paragraph{Decoding.}
If at least three parts test positive, scan any three positive parts
in the last batch. If exactly two do, scan both. In the latter case
one part contains a full pair and the other a further mark.
Both scans fit in $s$ tests. Otherwise keep the unique positive part.

Read the position answers in order. Until two tests at one position
are both positive, every group read so far is empty of marks. A
present index can use only zero or the unique positive sign, if any.
Thus after $k$ such positions all present indices together have at
most $U_k$ candidate endpoints. On the first double positive, scan
the preceding candidates and the group for that position. If the
group is empty of marks, two different indices are present. If it
is positive, it supplies a mark in addition to the pair. Either way
the scan contains three marks.

If no double positive occurs, form a word $v$ from the observed
nonzero signs, using zero when neither sign occurs. Every present
word is obtained from $v$ by replacing some nonzero signs with zero.
Write $w_*$ for the weight of $v$. If a weight test with $w<w_*$
is positive, scan the candidates and that group. If the group is
empty of marks, there is a present word of weight $w$. This word
alone could not have produced $v$. Again two indices are present.

Otherwise every present word has weight at least $w_*$, so every
present word equals $v$. The promise now forces both endpoints of
this one index. A positive ordinary group or a positive weight test
at any weight different from $w_*$ yields a positive external group.
Otherwise the only possible external marks are in the weight group
for $w_*$. The pure union test decides whether it is positive.
There is no such group if $w_*=q$. Scan a certified positive group
if one exists. If none exists, the pair is the entire marked set.

\paragraph{Cost.}
All scans above use at most $s$ tests. Since
\[
 \sum_{k<q}U_k+qU_q\le 6\cdot 3^q+2q2^q=O(m),
\]
at most $m^2/s-2q+O(1)$ ordinary groups are needed. The first batch
has size at most $3q+m^2/s-2q+O(1)=m+\tfrac12\log m+O(1)$.
In particular a single index word suffices even when there are
arbitrarily many marks and the external promise is absent.

\section{A lower bound for one further mark}\label{sec:lower}

We prove the lower bounds of Theorem~\ref{th:base}. In fact the proof
needs only $N\le m^U$ for some fixed $U$. We may assume $C$ positive,
since that promise restricts the inputs. The peak bound follows from
$tK_t\ge M_t$.

\subsection{A terminal batch and sunflower switches}

We will use two elementary facts about a fixed batch. In a set of
available units, repeatedly remove a unit if some test contains
exactly that one remaining unit. The number removed is at most the
number of tests, since the test used becomes empty. When the process
stops, opening all remaining units gives the same answers after the
removal of any \emph{one} of them. Here an open unit means that all
its points are marked. If there are also fixed marks, ignore all
tests hitting them before starting. Adding fixed open units after
the process can only protect more positive answers.

A sunflower is a collection of sets with a common core and pairwise
disjoint nonempty remainders, called petals. A single set may use the
empty core. The classical sunflower lemma is due to Erd\H{o}s and
Rado~\cite{er}. The following rough estimate suffices.

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:flower}
Every family of $N$ distinct $h$-element sets has a sunflower of size
at least $N^{1/h}/h$.
\end{lemma}
\begin{proof}
For $h=1$ take the whole family. If a maximal disjoint subfamily is
too small, its union has fewer than $N^{1/h}$ points and meets every
member. Some point lies in more than $N^{1-1/h}$ members. Delete
that point in this subfamily, apply induction, and put it back in
the core.
\end{proof}

\begin{lemma}[Cost of two sets of switches]\label{lem:switch}
Fix a sunflower of $f$ witnesses. Suppose a batch of $s$ tests must
find $h+1$ marks whenever the internal marks consist of the core and
any nonempty collection of whole petals, and the external marks form
any nonempty subset of a fixed set of size $z\ge1$. Then
\[
                         f+z\le s+2 .
\]
\end{lemma}
\begin{proof}
Fix the core, take the petals and external singletons as units, and
apply the deletion rule. If two petals remain, open all remaining
units and fix any one external point as marked, even if previously
removed. Every open unit other than the fixed point can be switched
off separately while preserving the answers and the promises.
The common marks number at most the core size plus one, hence at most
$h$. If two external points remain, fix a petal instead and open all
remaining units. Only the core and that petal are forced. Both cases
are impossible. At least $f-1$ petals and $z-1$ external points have
therefore been deleted.
\end{proof}

The same argument with only one collection of $z$ external singletons
shows that finding a mark in an arbitrary nonempty subset of that
collection in a single batch requires at least $z-1$ tests.

\subsection{A statement that survives conditioning}

Let $I=\bigcup\R$. For the proof only, take a countably infinite set
$B$ of external points disjoint from $I$. All tests and all marked
sets are finite. There is a finite indexed list $\HH$ of old positive
requirements, possibly empty. Each requirement is a finite nonempty
subset of $I\cup B$. The marked set must contain some $x\in\R$ and
meet every requirement. We still ask for $h+1$ marks or a correct
report of insufficiency. The infinite supply of unused points lets us
add two spare points whenever needed. In a full marking of external
points we use only the finitely many points in the relevant tests and
requirements, together with such spares.

Fix an ambient scale $m\ge2$ throughout the induction. We use
$y_+=\max\{y,0\}$. A trace on $B$ means intersection with $B$.

\begin{proposition}\label{prop:induct}
Suppose that the auxiliary problem can be solved in $t\ge1$ rounds
with total budget $S\le D_0m$ and $N\le m^U$. At least one of the
following alternatives holds, with constants depending only on
$t,h,D_0,U$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{it:ordinary} Some $Q\in\HH$ is disjoint from $I$ and
\begin{equation}\label{eq:single}
            |Q|\le \left(\frac{(S-\log N)_+}{t}\right)^t+O(m^{t-1}).
\end{equation}
\item\label{it:split} There are $b=2$ or $3$ distinct indices in $\HH$
whose external traces have union of size at most
\begin{equation}\label{eq:bundle}
                        (S/t)^t+O(m^{t-1}\log m).
\end{equation}
If $b=2$, no witness in $\R$ meets both requirements.
\end{enumerate}
If $N=1$ and all requirements are external, alternative
\ref{it:ordinary} always holds.
\end{proposition}

For a list of tests the \emph{pattern} of $x$ is the binary vector
recording which tests meet $x$. The last condition in
\ref{it:split} leaves at most three patterns for two tests. For three
tests there are at most eight. In either case a largest pattern class
has size at least $N/3^{b-1}$. This counting argument is the source
of the base three.

\Needspace{6\baselineskip}
\begin{proof}[Proof of Proposition~\ref{prop:induct}]
We prove both assertions together.

\paragraph{One round.}
Perform the deletion rule on the external traces of the final tests,
obtaining a deleted set $P$ of size at most $S$. Let $J$ consist of the
old requirements with at most one external point outside $P$.
No witness meets all of $J$. Otherwise, mark just that witness
internally and open the remaining external points. Withdrawing any
one marked external point preserves the answers and all old
requirements. This leaves only $h$ common marks in an answer class
containing inputs of sufficient size.

Thus $J$ is nonempty. In the special case $N=1$ with only external
requirements, any member of $J$ gives \eqref{eq:single}.
If $|J|=2$ take both members, and if $|J|>2$ take any three.
Their external union has size at most $S+3$, giving
\eqref{eq:bundle}. It remains to consider $J=\{Q\}$. This $Q$
misses every witness, so $Q\subseteq B$.

Take a sunflower of size $f$ as in Lemma~\ref{lem:flower}. Fix the
core and remove all other internal points outside this sunflower.
Redo the deletion with petal switches and external singletons, ignoring
tests that meet the core. For the resulting deleted set $P'$ of units,
$P'\cap B\subseteq P$. Indeed, at the first deletion of an external
point outside $P$, its test would have exactly one point in
$B\setminus P$, contradicting the first stopping rule. All old
requirements other than $Q$ therefore still have at least two
external points outside $P'$. The proof of Lemma~\ref{lem:switch}
now applies with all undeleted external points open and the distinguished
external set $Q$. The other old requirements survive every single
withdrawal. Thus $|Q|+f\le S+2$. Since $N^{1/h}/h\ge\log N-O_h(1)$,
this proves \eqref{eq:single}.

\paragraph{Choosing tests from a fixed first batch.}
Let $t\ge2$, $r=t-1$, and assume the statements for $r$ rounds.
Let $k$ be the size of the first batch. Put
\[
 L=((S-k)/r)^r,\qquad T=L+c_0m^{r-1}\log m.
\]
Choose $c_0$ large enough to dominate both inductive size bounds
for budget $S-k$. This works even for a small remaining budget, since
the reference scale is still $m$.

Maintain a deleted set $D'\subset B$ and a nonempty family
$\R'\subseteq\R$, initially $\varnothing$ and $\R$. Write
$I'=\bigcup\R'$. For every first-batch test selected so far the answer
is fixed on all inputs supported on $I'\cup(B\setminus D')$ containing
some $x\in\R'$. Unselected first-batch answers are provisional.

While every old requirement has more than $T$ points in
$B\setminus D'$, temporarily require a hit in each such external
remainder. Mark all current internal and relevant external points to
choose one first-batch transcript. The old requirements for the
remaining $r$ rounds are the external remainders and all nonempty
restricted traces of unselected first-batch tests. Every input of this
new problem gives the chosen first-batch transcript. It therefore
has a common continuation of cost at most $S-k$. The inductive
statement selects only previously unselected first-batch indices,
since the external remainders of the original requirements are too large.

In case \ref{it:ordinary} answer the selected test negatively and add its
external remainder to $D'$. It misses $I'$ and the increase is at most
\begin{equation}\label{eq:ordinary}
        \left(\frac{(S-k-\log|\R'|)_+}{r}\right)^r+O(m^{r-1}).
\end{equation}
In case \ref{it:split} retain a largest pattern class and answer the
$b$ selected tests by that pattern. Add to $D'$ only the external
points of tests answered negatively. The increase is at most $T$,
and $\log|\R'|$ drops by at most $b-1$. Every retained witness supplies
the positive answers. No retained internal point can turn a negative
answer positive. This proves the invariant. Changing the provisional
answers is legitimate since the first batch was fixed before any of
them were received.

After $\ceil{\log N}$ splits we keep just one surviving witness $x$
and set all other internal points to zero. If $N=1$ we do this at
once. For each subsequent application of induction temporarily omit
unselected tests meeting $x$ and tests with empty restricted trace.
The remaining requirements are external, so the special assertion
for $r$ rounds gives a single negative test with external increment
at most $L+O(m^{r-1})$. Only that index is selected. Temporary omissions
consume no indices and add no points to either deletion set used in
this proof.

\paragraph{Counting actual deletions.}
Each step uses a fresh index, so some old requirement must eventually
have at most $T$ external points left. Stop at the first such time.
Write $a$ for the sum of $b-1$ over splits. Let $\lambda$ be the
logarithm of the final family size if no witness has been fixed, and
zero after fixing. Then
\[
          a+\lambda\ge\log N,\qquad
          L_\lambda=\left(\frac{(S-k-\lambda)_+}{r}\right)^r .
\]
The first inequality follows either by multiplying retained fractions
or from the number of splits before fixing. Every single step costs
at most $L_\lambda+O(m^{r-1})$ points by \eqref{eq:ordinary} or the special
assertion. Each split counts as one deletion step and uses $b$ indices,
so there are at most $k-a$ steps. There are only $O(\log m)$ splits,
and $T-L_\lambda=O(m^{r-1}\log m)$ by the difference of powers.
Consequently
\begin{align}
 |D'|&\le(k-a)L_\lambda+
       O\bigl(km^{r-1}+m^{r-1}\log^2m\bigr)\notag\\
 &\le\left(\frac{(S-\log N)_+}{t}\right)^t+O(m^r).
 \label{eq:actual}
\end{align}
When $S-k-\lambda>0$, use the arithmetic--geometric mean inequality
on $k-a$ and $r$ copies of $(S-k-\lambda)/r$. Otherwise the product
vanishes.

\paragraph{Checking the original internal support.}
Take an old $Q$ with at most $T$ external points left. If it misses
the original $I$, then $|Q|\le |D'|+T$ proves \eqref{eq:single}.
This also settles the special assertion. It remains to handle a requirement meeting $I$, even if it misses $I'$.

Suppose $Q$ meets $I$. Let $F$ consist of precisely the first-batch
indices actually selected, and let $Q_i$ denote their original tests.
Form a separate set
\[
                     D^+=\bigcup_{i\in F}(Q_i\cap B).
\]
It contains $D'$. Each step contributed at most $T$ to this union
because all earlier actual deletions were already included. Hence
$|D^+|\le |F|T$. This union includes the external traces of selected
positive tests, but none of the temporarily omitted tests unless
subsequently selected.

Call an old requirement short if at most $T$ of its external points
lie outside $D^+$. If some original witness $x$ meets all short
requirements, temporarily keep only $x$ internally and set $D^+$
to zero. Recompute the answers on $F$, which is possible because their
entire external traces lie in $D^+$. Require the other old requirements
to be hit in their external remainders. As in the fixed-witness step,
the special assertion for $r$ rounds selects an unused first-batch
test avoiding $x$ with at most $T$ external points outside $D^+$.
Add its index to $F$ and its full external trace to $D^+$. We may
choose a different original witness on the next iteration.

When this extension stops, $|D^+|\le kT$ and no witness meets all
short requirements. They include $Q$, which some witness meets,
so there are at least two. Take both if exactly two, and any three
otherwise. Their original external union has size at most
\[
               (k+3)T\le(S/t)^t+O(m^{t-1}\log m)
\]
by $kL\le(S/t)^t$. This proves \eqref{eq:bundle}. The extension was
used solely to find old requirements. No point of $D^+\setminus D'$
was charged in \eqref{eq:actual}.
\end{proof}

\begin{proof}[Lower bounds in Theorem~\ref{th:base}]
Fix all unused internal points as unmarked. Adjoin infinitely many
external points that the strategy ignores, and take $C$ as the only
old requirement. The original region already has at least $h+1$ marks, so
ignoring the additional points is safe. We may suppose
$S\le tm+\log N$, hence $S=O(m)$. With one old requirement only
\eqref{eq:single} is possible, yielding
\[
             m^t\le \left(\frac{(S-\log N)_+}{t}\right)^t+O(m^{t-1}).
\]
Taking the difference of $t$th powers gives
$S\ge tm+\log N-O(1)$ as claimed.
\end{proof}

\section{Common labels for overlapping witnesses}\label{sec:labels}

A witness can determine one label even when several of its points
are queried. We record a sufficient condition under which this saves
tests. The condition also specifies which extra marks may safely be
discarded after a label is known.

\begin{definition}\label{def:labels}
Fix a positive integer $g$ and a constant $A\ge1$. For each
$j\in[g]=\{1,\ldots,g\}$ take a subset $P_j\subseteq V$ and a
surjection $\lambda_j:P_j\to[d_j]$. A system of \emph{common labels}
satisfies the following conditions.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every witness $x$ meets each $P_j$. All points of $x\cap P_j$
have one label, denoted by $\lambda_j(x)$.
\item Each label in $P_j$ has at most $A m^{t-1}/d_j$ points.
\item Let $J\subseteq[g]$ be a set of unfinished labels. Choose any
sets $T_j\subseteq[d_j]$ for $j\in J$ and singletons $T_j$ for
$j\notin J$. The union of the compatible witnesses satisfies
\begin{equation}\label{eq:cover}
 W(T)=\bigcup_{\substack{x\in\R\\ \lambda_i(x)\in T_i\ \forall i}}x,
 \qquad
 |W(T)|\le A\left(1+\sum_{j\in J}|\lambda_j^{-1}(T_j)|\right).
\end{equation}
\end{enumerate}
\end{definition}

The sets $P_j$ may overlap or leave points uncovered. If two labels
occur among the marked points of a single $P_j$, at least one such
point lies outside any one marked witness. When $J$ is empty,
\eqref{eq:cover} bounds the number of points in all remaining
witnesses by $A$.

\begin{theorem}[Common labeling]\label{th:label}
For any system in Definition~\ref{def:labels}, a single strategy gives
\begin{align*}
 M_t(\R,m)&\le tm+\sum_{j=1}^g\lgthree d_j+O_{t,h,D,g,A}(1),\\
 K_t(\R,m)&\le m+\frac1t\sum_{j=1}^g\lgthree d_j+O_{t,h,D,g,A}(1).
\end{align*}
\end{theorem}

\subsection{An early exit and its cost}\label{sec:fallback}
With $r\ge1$ rounds left, on a set of size at most $u$ we can recover
$\min\{b,\text{number of marks}\}$ distinct marks using at most
$b\ceil{u^{1/r}}$ tests per round. Use a tree of depth $r$ with
branching number $\ceil{u^{1/r}}$ and pad with known empty leaves.
Test the children of all retained nodes, keeping up to $b$ positive
children in total, or all if fewer. This preserves the requested
number and ends at individual points. For $u=0$ no test is needed.

Suppose we have retained an internal set of size at most $u$ that
contains a marked witness, and a single external group. Suppose also
that their union has at least $h+1$ marks. The external group alone
need not be positive. Use the preceding tree with $b=h+1$ internally
and $b=1$ externally, in parallel. With $r$ rounds left, the external
group may have capacity
\begin{equation}\label{eq:reserve}
 G_r(u)=\bigl(\floor m-(h+1)\ceil{u^{1/r}}\bigr)^r
\end{equation}
whenever the quantity in parentheses is nonnegative. It is an integer,
so the combined cost per round is at most $\floor m$. If
$u\le\epsilon m^r$ with $\epsilon>0$ small enough, this integer
is at least $m/2$ for large $m$. The loss in capacity is
\begin{equation}\label{eq:loss}
               m^r-G_r(u)=O_{t,h}\bigl(m^{r-1}(u^{1/r}+1)\bigr).
\end{equation}
The root in this expression still permits a geometric sum.

\subsection{Allocating digits to rounds}

Give the $d_j$ labels distinct ternary words of lengths
$\ell_j=\ceil{\log d_j}$ and put $\ell=\sum_j\ell_j$.
Index rounds by the number $s$ of rounds remaining, in decreasing
order. For $s=t,\ldots,2$ take as many of the next digits of each word
as possible, up to
\[
                  q_*=\ceil{\log m}+\ceil{\log(1+D)} .
\]
All words fit since $d_j\le |V|$. Denote these field lengths by
$q_{s,j}$ and their sum by $q_s$, with $q_1=0$. Fields of length
zero are skipped. Define
\begin{equation}\label{eq:budget}
 b_s=\ceil{m+\ell/t-q_s}+1,\qquad
 V_s=\prod_{i=1}^s b_i .
\end{equation}
Here $b_s=m+O(\log m)$, and $\sum_s(b_s-m)\ge t$. Expanding the
product gives
$V_t\ge m^t+tm^{t-1}-O(m^{t-2}\log^2m)\ge m^t$
for all sufficiently large $m$.

On an ordinary continuation, the external region is known positive
and has at most $V_s$ points. All marked points of each $P_j$ have
the same prefix already decoded for that set. A fully decoded label
is called finished. For unfinished labels let $T_j$ be all labels
with the known prefix, and use the decoded singleton for a finished
one. Retain
\begin{equation}\label{eq:retained}
        Y(T,J)=W(T)\ \cup\ \bigcup_{j\in J}\lambda_j^{-1}(T_j).
\end{equation}
In particular every true witness remains, as do all marked points of
each unfinished set. At $s=1$ the set $J$ is empty. Scanning $W(T)$
and the external region then costs at most $b_1+A$ tests.

If $C$ is not guaranteed positive, test all of $C$ in the first batch.
In that same batch partition \emph{all} of $V$ into a sufficiently
large constant number of nearly equal parts and test the parts.
If $C$ is empty of marks, take $h+1$ positive parts if possible,
and otherwise take all positive parts. The tree strategy on their
union uses at most $m$ tests in each remaining round for a sufficiently
fine constant partition. If it finds too few, all marks have been
retained. Every other first-round test below is still asked on this
branch. When $C$ is positive the construction can ignore extra points
that belong to no witness and no unfinished set.

\subsection{The tests and their capacities}\label{sec:stage}
Let $s\ge2$, $r=s-1$, $L=V_r$ and $\tau=2/3$. At the beginning
of the round every still unfinished word has used $(t-s)q_*$
digits. After $k$ positions of its current field without a double
positive, each such position permits at most two symbols. Before
its weight check, the number of candidate points for that label is
at most
\begin{equation}\label{eq:shrink}
 \frac{A m^{t-1}}{d_j}\,2^k3^{\ell_j-(t-s)q_*-k}
                   \le 3A m^r\tau^k .
\end{equation}
Thus $|Y(T,J)|=O(m^r)$ at the start of the round.
Partition this initial $Y$ into a sufficiently large constant number
of nearly equal parts and test each part. If at least $h+1$ are
positive, choose $h+1$ and finish by the tree strategy. Otherwise
intersect the retained points in this round with the union of the
positive parts. There are then at most $\floor{\epsilon m^r}$
candidates. A witness may cross these parts.

For each nonempty field put the following tests in the batch, using
the points of $P_j$ with the prefix known at the start of the round.
\begin{itemize}
\item For each position, test the positive sign and the negative sign
separately. Adjoin the same external group to both tests.
\item For each weight $0,\ldots,q_{s,j}-1$, test the points of that
field weight with a separate external group.
\item Test the union of all weight groups of the field, with no
internal points.
\end{itemize}
The external groups for different positions and weights, including
across different fields, are disjoint. Test the rest of the external
region in ordinary groups of capacity $L$, one test per group.

The order for \emph{reading} these tests is as follows. In layer
$k+1$, read the $(k+1)$st position of each field having that many
digits. Immediately after the last position of a field read its
weight tests, before passing to another field. A word completed by
a successful check is removed from $J$ immediately. A checked field
with more digits in a future round has length $q_*$, so it cannot
run out before a longer field in this round.

At a position of layer $k+1$ or at its following weight check, each
word still in $J$ has passed at least $k$ positions of this field
before the current decision. In \eqref{eq:retained} restrict $T_j$
further by the symbols allowed so far. By \eqref{eq:cover} and
\eqref{eq:shrink} the current candidates in the positive parts
are bounded by
\begin{equation}\label{eq:uk}
 u_k=\min\left\{\floor{\epsilon m^r},
       \ceil{A+3A(A+1)g\,m^r\tau^k}\right\}.
\end{equation}
Use capacity $\min\{L,G_r(u_k)\}$ for every group at this layer,
including all weight groups of a field ending here. These are
predetermined capacities independent of the answers. Empty padding
and empty groups are harmless.

\subsection{When a decision is valid}
If a position gives two positive answers, retain the candidates
\emph{before} that position and its external group. If the group
has no mark, two different true labels occur in the current $P_j$.
It is still unfinished, so \eqref{eq:retained} contains both the
witness and an additional marked point. If the group is positive,
it supplies the extra point. Apply Section~\ref{sec:fallback}.

Otherwise the position group is empty of marks. Keep zero and the
unique observed sign, if any, as allowed symbols. For a field that
has passed all its positions let $v$ be the word of observed signs,
with zeros for positions having no sign. If a weight test below the
weight of $v$ is positive, retain its group and the current candidates
\emph{before finishing this label}. An empty group would imply that
a lower-weight word was present and could not have produced all the
observed signs. There are then two true labels. This is again a valid
early exit. If no such test is positive, every true field is obtained
from $v$ by zeroing some positions but has weight at least that of
$v$. Thus every true field equals $v$. Update the prefix and, if
complete, the set $J$.

After all fields pass, any positive ordinary group or positive weight
test at a weight different from that of its observed field certifies
a positive external group. If there is no such answer, each field
has at most one group that could be positive, at its observed weight.
The pure union tests locate one, since the external region is positive.
If there are no fields, only the ordinary tests are needed.
Keep just one certified positive external group, of size at most
$V_r$, for the next round. These rules preserve every marked witness
on an ordinary continuation. Once a label is finished, extra points
of its set can be discarded unless needed in \eqref{eq:retained}.
An extra point used at a later early exit always belongs to a label
still unfinished at that exit.

\subsection{Counting and examples}
\begin{proof}[Proof of Theorem~\ref{th:label}]
There are $q_s$ position groups and $q_s$ weight groups. By
\eqref{eq:uk}, for the positions we have
\[
        \sum u_k^{1/r}
          =O\left(\log m+m\sum_{k\ge0}\tau^{k/r}\right)=O(m).
\]
For a field of length $q>0$ all its weight groups use layer $q$,
and $q u_{q-1}^{1/r}=O(q+mq\tau^{(q-1)/r})=O(m)$ uniformly in
$q$. By \eqref{eq:loss} and
$|L-m^r|=O(m^{r-1}\log m)$, the combined loss from $2q_s$ full
groups of size $L$ is $O(m^r+m^{r-1}\log^2m)=O(L)$.

Pad the external region to $V_s=b_sL$ with known empty points. There
is room for the special groups since $q_s=O(\log m)$. The remaining
points need at most $b_s-2q_s+O(1)$ ordinary tests. Add $3q_s$
position and weight tests and a bounded number of other tests. The
batch size is at most
\[
                     b_s+q_s+O(1)=m+\ell/t+O(1).
\]
The last scan and all early exits satisfy the same bound.
\end{proof}

\begin{proof}[Upper bounds in Theorem~\ref{th:base}]
For pairwise disjoint witnesses use $P_1=\bigcup\R$ and label each
point by the unique witness containing it. A label has $h$ points,
and when it is fixed at most $h$ points remain. For the full product
take $P_j$ to be the $j$th coordinate set and give each of its points
a distinct label. Each finished coordinate contributes just one point
to \eqref{eq:cover}. In both cases $\prod_j d_j=N$, so
Theorem~\ref{th:label} applies.
\end{proof}

\begin{example}[A sparse coordinate]\label{ex:sparse}
Suppose every witness has exactly one point in a given set $P$ and
each such point belongs to at most $b$ witnesses for fixed $b$.
Give the points of $P\cap\bigcup\R$ distinct labels. At most $hb$
points occur in witnesses of a fixed label, and the label count is
between $N/b$ and $N$. This includes bipartite graphs of bounded
degree on one side, with no degree restriction on the other.
\end{example}

\begin{example}[Color pairs]\label{ex:pairs}
Color the two sides of a bipartite graph with $a$ and $b$ colors.
Suppose every pair of colors contains at most $H$ edges for fixed
$H$. Split oversized classes on either side into pieces no larger
than the ceiling of the average class size on that side. This at
most doubles each color count. With both labels unfinished the
sets themselves cover every witness. With one color fixed, each
remaining color contributes at most $2H$ endpoints. With both fixed
at most $2H$ points remain. Thus \eqref{eq:cover} holds, and
$ab=O(N)$ gives a bounded error even for two rounds.

For example, on two copies of the residues modulo $n$ join $i$ to
$i,i+1,\ldots,i+d-1$ modulo $n$, where $1\le d\le n$. Give every
left vertex its own color. Color the right vertices by reducing
their representatives in $\{0,\ldots,n-1\}$ modulo $d$. Even an
interval that wraps around contributes at most two vertices of a
given color. Here $ab=nd=N$, while the ratio $n^2/N=n/d$ can diverge.
\end{example}

\section{Regular graphs and a second encoding}\label{sec:regular}

For a general regular graph it can be expensive to make every pair
of colors determine only constantly many edges. Instead the first
batch reads a left vertex $x$ and a right color $j$. Once these
are known, only the neighbors of $x$ of color $j$ are needed on the
right. With another coding round available, that particular list
can be given new labels.

\subsection{The cost of a coloring}

Consider a $d$-regular graph as in Theorem~\ref{th:regular}. Only the
$n$ nonisolated vertices on each side are encoded. Added isolated
points are included in the initial test partition for the case
$C\cap E=\varnothing$, as in Section~\ref{sec:labels}. When the external
region is known positive they can be ignored.

Suppose a right coloring $\lambda_B$ uses a palette of $q$ colors with
at most $C_0 n/q$ vertices of each color. Every left vertex has at
most $u$ neighbors of any one color, where $1\le u\le C_0q$ and
$C_0$ is fixed. We take $q\le2n$. The following statement keeps
track of the constants when $q$ and $u$ both grow.

\begin{proposition}\label{prop:color}
For $t\ge3$ and $u\le C_1m^{t-2}$ with fixed $C_1$, the coloring yields
\begin{equation}\label{eq:manycolor}
 M_t\le tm+\log(nqu)+O(1),\qquad
 K_t\le m+\tfrac1t\log(nqu)+O(1).
\end{equation}
For $t=2$ it yields
\begin{equation}\label{eq:twocolor}
 M_2\le 2m+\log(nq)+u+O(1),\qquad
 K_2\le m+\tfrac12\log(nq)+u+O(1).
\end{equation}
The constants are independent of $u,q,n,d$. The first batch uses
at most three exceptional unions in Definition~\ref{def:partition}.
\end{proposition}

\begin{proof}
Encode the left vertices by distinct words of length
$\ell_A=\ceil{\log n}$ and the right colors by distinct words of
length $\ell_B=\ceil{\log q}$. Read both entire words in the first
batch, even if one exceeds $\ceil{\log m}$ digits. Use the tests and
reading order of Section~\ref{sec:stage}, with one field per side.
A zero-length word is finished at the start. The two pure unions of
weight groups and an optional test of $C$ are the only possible
exceptional unions. The tree strategy handles any early exit.

We check the reserve for that first batch directly, since the
multiplicity $u$ need not be bounded. Write $r=t-1$ and $\tau=2/3$.
At a position in layer $k+1$ or its following weight check, each
unfinished side has passed at least $k$ positions. On an unfinished
left side at most $3n\tau^k$ vertices remain, and on an unfinished
right side at most $3C_0n\tau^k$ remain. If the left side is finished,
there is exactly one marked nonisolated left vertex.

If the right side is finished first, every marked nonisolated right
vertex has one known color. Only the left side can now trigger an
early exit. Keep on the right just the vertices of the known color
adjacent to some candidate left vertex. Every true edge survives.
An extra internal mark needed to justify a subsequent exit is on
the left. The number of retained right vertices is bounded by
\begin{equation}\label{eq:geometric}
 \min\{C_0n/q,\,3un\tau^k\}
 \le n\sqrt{3C_0u/q}\,\tau^{k/2}
 \le \sqrt{3}\,C_0 n\tau^{k/2}.
\end{equation}
At an exit during the right weight check itself the right side is
still unfinished, so the earlier bound applies.

After intersecting with the positive parts of the initial constant
partition, the candidate bound \eqref{eq:uk} may thus be replaced by
\[
      \min\{\floor{\epsilon m^r},\,
                \ceil{C_2(1+m^r\tau^{k/2})}\}
\]
for a fixed $C_2$. The same geometric sum proves a total loss
$O(m^r)$ in capacity. In particular, weight groups still have this
bound since $z\tau^{(z-1)/(2r)}$ is bounded for integers $z\ge1$.

On an ordinary continuation the sole marked nonisolated left vertex
$x$ and the common color $j$ of the marked nonisolated right vertices
are known. The set
\[
                       B_{x,j}=\{y:xy\in\R,\ \lambda_B(y)=j\}
\]
contains a mark by the promise. A positive external group has also
been found. For $t=2$ use \eqref{eq:budget} with $\ell=\ell_A+\ell_B$
and $q_2=\ell$. The last scan costs at most $b_1+u$ and the first
batch costs at most $b_2+q_2+O(1)$. This gives \eqref{eq:twocolor}.

For $t\ge3$ take $\ell=\ell_A+\ell_B+\ceil{\log u}$ and
$q_t=\ell_A+\ell_B$. Allocate the remaining $\ceil{\log u}$ digits
to rounds $s=t-1,\ldots,2$ as in Section~\ref{sec:labels}, increasing
the constant in $q_*$ to accommodate $C_1$. The same product
calculation gives $V_t\ge m^t$. After the first round, take the
marked $x$ as one output. Use the one-label construction on the
positive list $B_{x,j}$ and the retained external group to find two
more marks. Pad the list to $u$ with known empty points and give
it its own fresh word assignment. The only external size condition
at entry is the bound $V_{t-1}$ already provided. Keeping the original
$b_s$ throughout, every batch costs at most $m+\ell/t+O(1)$,
which proves \eqref{eq:manycolor}.
\end{proof}

\subsection{Coloring the neighborhoods}

We include the probability argument to make uniformity in the degree
explicit. These distributions are used to select a fixed coloring
before any search input is seen.

\begin{lemma}[Symmetric local lemma, a sufficient condition]\label{lem:lll}
Let a finite family of events each have probability at most $\eta$.
Each event is independent of the joint information generated by all
but at most $H$ of the other events. If $4\eta(H+1)\le1$ then there
is positive probability of avoiding every event.
\end{lemma}
\begin{proof}
Put $z=1/(2(H+1))$, so $\eta\le z(1-z)^H$. Induct on the number
of other events conditioned to be absent. The conditional probability
of a given event is at most $z$. Indeed first exclude the nonneighbors,
which does not change its probability. If there are any neighbors
to exclude, the denominator for also excluding them is at least
$(1-z)^H$ by the chain rule and the induction hypothesis with
shorter lists. The numerator is at most $\eta$. The same chain rule
keeps every conditioning probability positive and gives the conclusion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:regular}]
The lower bounds follow from Theorem~\ref{th:base}. For the upper
bounds give each right vertex one of $q_0$ colors independently and
uniformly. A bad event at a left vertex depends only on the colors
of its $d$ neighbors, so at most $d(d-1)$ other events can share a
variable with it.

First suppose $t\ge3$. Take $q_0=\ceil{\sqrt d}$, and let a bad
event mean that some color occurs at least $l=\ceil{8\sqrt d}$
times in this neighborhood. If $l>d$ the event is impossible.
Otherwise its probability is at most
\[
 q_0\binom dl q_0^{-l}
        \le q_0\left(\frac{ed}{lq_0}\right)^l\le q_0(e/8)^l.
\]
For large $d$ Lemma~\ref{lem:lll} gives a coloring with no bad
event. The finitely many smaller degrees are covered by increasing
an absolute constant in $u=O(\sqrt d)$. Split each color class into
pieces of at most $\ceil{n/q_0}$ vertices and use a separate color
for each piece. This gives at most $2q_0$ colors without increasing
the multiplicity. Pad to $q=2q_0$, so each class has size at most
$4n/q$. Now $qu=O(d)$, $u=O(q)$ and
\[
               u=O(m^{(t-1)/2})=O(m^{t-2}).
\]
This is the range needed in \eqref{eq:manycolor} and proves the
claimed bounds in three or more rounds.

For two rounds put
\[
 l=\ceil{\sqrt{1+\ln d}},\qquad
 q_0=\ceil{d\,[8(d+1)^3]^{1/l}} .
\]
If $q_0\ge n$, give every right vertex a separate color. Otherwise
forbid $l+1$ neighbors of a left vertex from receiving the same color.
The bad-event probability is at most
\[
           \binom d{l+1}q_0^{-l}
                  \le d(d/q_0)^l\le \frac{d}{8(d+1)^3}.
\]
Lemma~\ref{lem:lll} again applies. Split large colors as above.
In either case $u\le\min(d,l)$, $u\le q$, and
$\log(q/d)=O(1+\ln(d+1)/l)$. The two costs in
\eqref{eq:twocolor} give the stated errors.
\end{proof}

The square root in the two-round estimate comes from balancing
the price of more colors against the length of the list scanned
in the last batch. We next show that this order of loss is forced
for some regular graphs even when the first batch is free to mix
the internal vertices in arbitrary ways, subject only to
Definition~\ref{def:partition}.

\section{A sharp obstruction for two rounds}\label{sec:obstruction}

We prove Theorem~\ref{th:obstruction}. The reduction in this section
uses neither a prescribed code for vertices nor a prescribed decoder.
Its purpose is to extract a small amount of information from the
\emph{actual} first batch. We will use only graphs without isolated
points, and we promise a positive external block. Any strategy for
the weaker promise works on this restriction.

\subsection{How much information can a partition carry?}

Fix $c$ and set $T=2^c$. Each external part has a type, the subset
of exceptional tests that use it. There are at most $T$ types.
Call the other tests ordinary in this section. Merge parts used by
no ordinary test according to type, and add one pure test per merged
part. This costs at most $T$ tests and can be ignored by the original
strategy. Assign each purely internal ordinary test an empty part of
its own. We have groups indexed by $i$, of sizes $z_i\ge0$, each with
$r_i\ge1$ ordinary tests whose external trace is exactly that group.

Write $k$ for the enlarged first-batch size and $s$ for the maximum
second-batch size. Put
\[
 L=s+3,\qquad \alpha_i=z_i/L,\qquad
 B=\sum_i(r_i-\alpha_i).
\]
Each $z_i\le s+1$. Indeed, fix the internal marks to a single edge
and allow any nonempty external subset of one group of positive
size. The first answers are constant and the second batch must
find one external mark. The single-collection bound following
Lemma~\ref{lem:switch} applies. Hence $0\le\alpha_i<1$ and
\begin{equation}\label{eq:slack}
       0\le B\le k-m^2/L\le k+s-2m+3 .
\end{equation}
The final inequality uses $L+m^2/L\ge2m$.

Call a group \emph{long} if $r_i=1$ and $\alpha_i>1/2$. Let $p$ be
the number of long groups, and write
\[
                      w=\sum_{i\ {\rm long}}(1-\alpha_i).
\]
All other groups together use at most $2B$ ordinary tests, since each
of them has $r_i-\alpha_i\ge r_i/2$.
The \emph{internal vector} of an edge records which first-batch tests
meet that edge, ignoring their external traces. Its \emph{shortened
vector} omits just the $p$ ordinary tests of long groups.

\begin{lemma}[Available vectors]\label{lem:available}
All shortened vectors of edges lie in a set of size at most
\begin{equation}\label{eq:alphabet}
                  C_c(1+B)^{2T}3^{B-w}.
\end{equation}
This set can be specified from $L$, the exceptional indices, and
the grouping and sizes of the ordinary tests kept in the shortened
vector, without knowing the edge set.
\end{lemma}

\begin{proof}
Call a group saturated by an edge if all its ordinary tests meet that
edge internally. Fix the edge and a type. Any nonempty subset of
the union of its saturated groups of that type gives identical first
answers when those are the only external marks. The ordinary answers
are fixed by saturation, and the exceptional answers are fixed by
the type. By the one-batch bound the union has at most $s+1$ points.
Thus every edge satisfies
\begin{equation}\label{eq:saturation}
                  \sum_{i\ {\rm saturated}}\alpha_i\le T .
\end{equation}
Define the available vectors by enforcing this inequality on the
retained groups alone. This is a necessary condition and depends
only on the stated data.

Here is a weighted count that will also give an explicit finite
version of the bound. Let $b$ be the number of retained ordinary
groups, so $b\le2B$. Put $H=3(1+b)^2$. Give a saturated pattern at
group $i$ weight $H^{-\alpha_i}$ and every other pattern weight one.
Every available ordinary vector has product weight at least $H^{-T}$.
Summing over \emph{all} patterns gives the product of the local sums
\[
  2^{r_i}-1+H^{-\alpha_i}
            \ \le\ 3^{r_i-\alpha_i}\exp(1/(1+b)).
\]
Indeed, when $r_i=1$ we have $\alpha_i\le1/2$, so
$1+H^{-\alpha_i}\le1+3^{-\alpha_i}\le3^{1-\alpha_i}$.
For $r_i=2$ and $\alpha_i\le1/2$ use $4\le3^{2-\alpha_i}$.
If $r_i=2$ and $\alpha_i>1/2$, the local sum is at most
$3+1/(1+b)\le3\exp(1/(1+b))$. For $r_i\ge3$ use
$2^{r_i}\le3^{r_i-1}$. Including at most $2^c$ exceptional patterns,
we obtain the explicit bound
\begin{equation}\label{eq:explicitcount}
                        2^c e H^T 3^{B-w}.
\end{equation}
Here the retained groups contribute exactly $B-w$ to the sum of the
exponents, and $\exp(b/(1+b))\le e$. This proves \eqref{eq:alphabet}.
\end{proof}

The next step is essential. It would be too expensive to record all
long tests when counting possible first batches.

\begin{lemma}[Recovering the omitted bits]\label{lem:long}
Among edges with a fixed shortened vector there are at most $2^T$
different complete internal vectors.
\end{lemma}
\begin{proof}
Fix a nonempty family with one shortened vector. Call a long group
active if its ordinary test meets some current edge internally.
Set aside types whose omitted bits are constant. If a remaining
type has just one active group, split by its bit and set aside the
type, whose other bits are all zero. Recompute activity in each
branch. Each path has at most $T$ binary decisions.

We show that this procedure cannot get stuck. Otherwise there are
unresolved types, each with at least two active groups. Allow external
marks only in the union $U$ of the active long groups of these types.
Require at least one external mark in each unresolved type, and require
that each active long test be positive, by an internal or an external
hit. The internal marks are exactly one current edge. These inputs
exist by marking all of $U$. They give a common first transcript.
The set-aside bits are fixed. Inactive groups of unresolved types
contribute zero.
Exceptional answers are fixed since every unresolved type has an
external hit and no other type is used. All remaining bits are given
by the shortened vector.

Apply the deletion rule to the external traces in $U$ of the common
second batch. At most $s$ points are deleted. Every unresolved type
has more than $L$ points in $U$, so it retains at least two.
At most one active group retains at most one point, because any two
active groups have combined size greater than $L=s+3$. If such a
group exists, choose a current edge hitting its test internally.
Otherwise choose any current edge. Mark that edge and all undeleted
points of $U$. Any one of the marked external points can be withdrawn
without changing either batch. In the first batch the one potentially
short group is protected by the chosen edge. In the second batch
the deletion rule protects every answer. The only common marks are
the two endpoints, a contradiction.
\end{proof}

\begin{lemma}[A bound on a complete class]\label{lem:full}
If $p>0$ and a complete internal vector occurs on a sunflower of $f$
edges, then $p(f+1)\le Lw$.
\end{lemma}
\begin{proof}
For any long group $i$ allow a nonempty collection of the sunflower
petals to be marked, together with the core and any nonempty subset
of that group. A union of edges with identical internal vector has
that same vector. All first answers are fixed since the external
marks lie in just one group and are nonempty. Lemma~\ref{lem:switch}
gives $f+z_i\le s+2$, so $f+1\le L-z_i$. Sum over long groups.
\end{proof}

\subsection{A short description forced by small cost}

Set $m=n=d^2$, $N=nd=d^3$ and fix a positive constant $\eps$ to be
chosen in terms of $c$. Suppose that a strategy, before the at most
$T$ added tests, has total cost at most
\begin{equation}\label{eq:assumption}
                  2m+\log N+\eps\sqrt{\ln d}.
\end{equation}
By \eqref{eq:slack}, $B\le\log N+\eps\sqrt{\ln d}+O_c(1)$.
We have $kL\ge m^2$ and $k+L\le2m+O_c(\ln d)$, so $k,L\sim m$.
Since all but $O_c(\ln d)$ first tests are ordinary tests of long
groups, $p\sim m$ as well.

For clarity, consider first a finite strategy with $p>0$. Put
$q=\floor{Lw/p}$. Lemma~\ref{lem:full} bounds the size of any
sunflower in a complete class by $q$. Such a class has at most $2q^2$
edges. Indeed, a maximal matching has at most $q$ edges, and its
endpoints cover the class. Each of them has degree at most $q$
within the class since a star is also a sunflower. Lemma~\ref{lem:long}
and \eqref{eq:explicitcount} give
\[
              N\le 2^c e H^T 3^{B-w}\cdot 2^T\cdot 2q^2.
\]
Here and below $b$ and $H=3(1+b)^2$ are as in the proof of
Lemma~\ref{lem:available}. Every sunflower in a single shortened
class has at most $2^Tq$ edges, by splitting it into complete classes.

For large $d$ we have $q\le 2w$ and $b\le2B$, so
\[
       N\le C'_c(1+B)^{2T}3^{B-w}(1+w)^2 .
\]
As $0\le w\le B=O_c(\ln d)$, taking logarithms gives
\begin{equation}\label{eq:w}
                  w\le\eps\sqrt{\ln d}+O_c(\ln\ln d).
\end{equation}
For fixed $c,\eps$ and sufficiently large $d$ we use the integer bounds
\begin{equation}\label{eq:PF}
 P=\ceil{N\exp(2\eps\sqrt{\ln d})},\qquad
 F=\ceil{6\cdot 2^T\eps\sqrt{\ln d}} .
\end{equation}
There are at most $P$ available shortened vectors by
\eqref{eq:alphabet} and $\ln 3<2$. No class of edges with one
shortened vector can contain an $F$-edge sunflower. Otherwise at
least $F/2^T$ petals lie in a single complete class, contradicting
\eqref{eq:w} and Lemma~\ref{lem:full}.

For the counting argument consider \emph{all} $n^2$ possible edges.
The shortened tests define a partition of them by their internal
vectors. We must count both this partition and the choice of available
cells. There are only $O_c(\ln n)$ retained tests, each specified
internally by a subset of the $2n$ vertices. After renumbering those
tests, specify which are exceptional, the grouping of the rest, their
group sizes in $[0,m^2]$, and $L=O(m)$. These integer data cost
$O_c((\ln n)^2)$ bits. By the definition in Lemma~\ref{lem:available}
they determine the entire available set, including cells that
happen to contain no actual edge. No arbitrary list of $P$ vectors
has to be encoded. In particular the count does not specify the labels of individual
external points or the internal traces of the omitted long tests.
The number of descriptions is therefore at most
\begin{equation}\label{eq:descriptions}
                         \exp(O_c(n\ln n)).
\end{equation}
A successful description must put all edges in its available cells,
of which there are at most $P$, and each such cell must avoid a
sunflower of size $F$.

\subsection{Random edges force a large sunflower}

Select each possible edge independently with probability $\rho=1/d$.
We first work without conditioning on regularity. Fix one description
as above with at most $P$ available cells. If at least half the
positions are unavailable, the probability that all selected edges
are available is at most $e^{-N/2}$. Otherwise put
\[
                 A_0=\floor{\frac{n^2}{4P}},\qquad
                 \mu=\rho A_0 .
\]
Available cells of size less than $A_0$ have total size at most
$n^2/4$. In each larger available cell take as many disjoint blocks
of $A_0$ positions as possible, leaving the remainder unused.
There are at least $n^2/(8A_0)$ blocks in total. We have
\[
 \mu=\Theta\bigl(\exp(-2\eps\sqrt{\ln d})\bigr),\qquad
 A_0/F^2\longrightarrow\infty .
\]

\begin{lemma}\label{lem:block}
For sufficiently small fixed $\eps>0$ depending only on $c$, every
block of $A_0$ positions contains an $F$-edge sunflower of selected
edges with probability at least $d^{-1/2}$ for all large $d$.
\end{lemma}
\begin{proof}
If some vertex meets at least $A_0/(4F)$ positions, split those
positions into $F$ disjoint sets each of size at least $A_0/(8F^2)$.
A selected edge in every set gives a star. Using
$1-(1-\rho)^l\ge 1-e^{-\rho l}\ge \rho l/2$ for $\rho l\le1$,
the probability is at least $(\mu/(16F^2))^F$.

Otherwise the maximum degree in the block is less than $A_0/(4F)$.
The probability of exactly $F$ selected edges is at least
$(\mu/(2F))^F/4$ for large $d$, by the binomial formula and
$\mu\to0$. Conditional on that count, expose the uniform sample one
edge at a time. After $j<F$ disjoint choices, at most
$2jA_0/(4F)\le A_0/2$ positions meet the used vertices. All positions
avoiding them are still available. At each step the conditional
probability of avoiding all earlier endpoints is at least $1/2$.
A matching, hence a sunflower with empty core, results with probability
at least $2^{-F}$ conditional on the count.

In either case the logarithm of the probability is at least
\[
       -F\bigl(2\eps\sqrt{\ln d}+O(\ln F+1)\bigr)
        =-\bigl(12\cdot2^T\eps^2+o(1)\bigr)\ln d .
\]
Choose $12\cdot 2^T\eps^2<1/4$.
\end{proof}

The block events are independent, even when the blocks share vertices,
since their sets of possible edges are disjoint. There are
$\Omega(d^3)$ blocks. Thus the probability that this description
succeeds is at most $\exp(-\Omega(d^{5/2}))$, also valid in the case
of many unavailable positions. By \eqref{eq:descriptions} the same
order of bound holds for the union over descriptions.

\subsection{Passing to exactly regular graphs}

\begin{lemma}\label{lem:balance}
In the independent model above the probability of a $d$-regular
bipartite graph is at least $(n+1)^{-2n}$.
\end{lemma}
\begin{proof}
Regard the graph as an $n$ by $n$ zero-one matrix. Each row sum
has a binomial distribution with mode $d$ (by the ratio of successive
probabilities), so the probability that every row sum is $d$ is at
least $(n+1)^{-n}$. Conditional on those row sums, all such matrices
are equally likely.

The most frequent column-sum vector is attained at $(d,\ldots,d)$.
Indeed, take two columns whose required sums differ by at least two
and transfer one unit from the larger to the smaller. Fix every
other column. The row sums determine which rows need zero, one or
two ones in the chosen columns. In the rows needing one, the number
of assignments is a binomial coefficient. The transfer moves its
lower index towards the middle and cannot reduce the coefficient.
Summing over the fixed columns and repeating transfers proves the
claim. There are at most $(n+1)^n$ column-sum vectors.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:obstruction}]
Since $n=d^2$, the probability in Lemma~\ref{lem:balance} is larger
than the union bound $\exp(-\Omega(d^{5/2}))$ for all large $d$.
Some exactly regular graph therefore has no successful description.
The assumed cost \eqref{eq:assumption} would give one. This proves
the total bound, and twice the peak always dominates the total.
\end{proof}

\section{Further questions}\label{sec:questions}

The opening example and Example~\ref{ex:pairs} show that a sparse
relation can sometimes be searched in two rounds to within a bounded
error of the witness lower bound. For regular graphs, one more round
always suffices to obtain that precision. It remains open whether
\[
                 M_2(\R,m)=2m+\lgthree(nd)+O(1)
\]
holds uniformly over all $d$-regular bipartite graphs when the first
batch is unrestricted. The same question for the peak asks for
$m+\tfrac12\lgthree(nd)+O(1)$.

The proof of Theorem~\ref{th:obstruction} explains a constraint on any
positive answer. With boundedly many exceptional unions, long groups
of the same type can all be made positive on one transcript. A
terminal batch then forces the bound in Lemma~\ref{lem:long}. For
general overlapping traces the same external marks may also change
many of the answers retained in the shortened vector. The argument
no longer supplies a common transcript. Thus a construction attaining
a uniform bounded error would have to use first batches outside every
fixed class in Definition~\ref{def:partition} on some graphs.

A second question concerns higher uniformity. The lower bound depends
only on the number of witnesses. The labeling criterion also uses
how many endpoints survive when some labels have been decoded. It
would be useful to determine when a bounded number of successive
labelings can control this quantity for a general family of
$h$-element sets.

\clearpage
\section*{Formal verification and disclosure}
\addcontentsline{toc}{section}{Formal verification and disclosure}

The accompanying Lean 4.37.1 project with Mathlib v4.37.1 proves
the mathematical conclusions of all four main theorems.
Checking instructions and the list of statements are in
\texttt{anc/Audit.lean}. All names below are relative to the
\texttt{Structured} namespace.

\paragraph{Model and costs.}
In \texttt{Tree.Solves}, a batch is fixed before its answers are
known. A leaf gives the same output for every input with that
transcript. It must exhibit $h+1$ distinct marks or correctly
report insufficiency. Each upper bound uses one tree under both
exterior promises, with both costs bounded on every legal path.
Extra marks and isolated internal points are allowed.
\texttt{Tree.ExactUpTo.minima} passes two-sided bounds to the
two separately optimized minima.

\paragraph{Statements to check.}
\begin{itemize}
\item Theorem~\ref{th:base}.
\texttt{Tree.oneLower} gives the lower bounds for arbitrary
witness families. For disjoint families see \texttt{Tree.oneDisjoint},
for products see \texttt{Tree.oneProduct} and for the labeling
criterion see \texttt{Tree.oneReal}.
\item Theorem~\ref{th:regular}.
\texttt{Tree.twoShort} and \texttt{Tree.twoMany} treat two and
at least three rounds. For Proposition~\ref{prop:color},
\texttt{Tree.colourBatches} bounds the two batches separately.
The known left vertex needs no further test, so the list size $u$
is charged once in each bound in \eqref{eq:twocolor}.
The first batch uses at most three exceptional unions.
\item Theorem~\ref{th:obstruction}.
\texttt{Tree.paperThree} and \texttt{Tree.threeLower} give two
proofs with different parameter choices. For each fixed $c$ and
all sufficiently large $d$, a single regular graph works for all
allowed first batches under both promises. The last batch is
unrestricted. \texttt{Tree.sharpPartition} combines the two bounds
for $c\ge3$.
\item Theorem~\ref{th:label}.
\texttt{Tree.fourReal} constructs the strategy for common
labelings with real bounds. The pools may overlap and need not
cover the internal set.
\end{itemize}

\paragraph{Scope.}
The formal proofs use full external traces and capped counts in
the induction of Section~\ref{sec:lower}, and count unordered sets
in the block estimate of Section~\ref{sec:obstruction}.
\texttt{Matching.opening} proves the explicit strategy in
Section~\ref{sec:match}. Two additional Lean checks of the
three-mark example and the optimal costs for the opening problem
were run separately and are outside the archive. Verification does not cover every intermediate
calculation in the exposition, the literature review or priority.

\paragraph{Contributions and use of AI.}
The author has checked and understood the problem, the main conclusions
and some examples. The author's review of the proofs and Lean code is
incomplete. OpenAI Codex developed the constructions and proofs,
searched the literature, ran finite checks, wrote and tested the Lean
files, and drafted and revised the text. A complete record of the
model versions is unavailable.

\paragraph{License.}
The paper and its accompanying Lean code are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.


\clearpage
\begin{thebibliography}{17}
\small\raggedright
\setlength{\itemsep}{2.5pt}
\setlength{\parsep}{0pt}
\bibitem{harm}
G. Araujo-Pardo, J.~J. Montellano-Ballesteros, M. Olsen and
C. Rubio-Montiel, On the harmonious chromatic number of graphs,
\emph{Bolet\'in de la Sociedad Matem\'atica Mexicana} \textbf{30}
(2024), article 59. \doi{10.1007/s40590-024-00632-5}.
Preprint \ax{2206.04822v4}.

\bibitem{scale}
N.~H. Bshouty, A tight scale-locality bound for partial detection in
non-adaptive group testing, \ax{2608.11858v1} (2026).

\bibitem{bh}
N.~H. Bshouty and C.~A. Haddad-Zaknoon,
On detecting some defective items in group testing,
\emph{Journal of Combinatorial Optimization} \textbf{51} (2026),
article 53. \doi{10.1007/s10878-026-01394-8}.

\bibitem{chuet}
Q. Chuet, Frugal colourings of graphs via sparse hypergraph colouring,
\ax{2603.23379v3} (2026).

\bibitem{db1}
A. De Bonis,
Group testing in arbitrary hypergraphs and related combinatorial
structures, in \emph{SOFSEM 2024}, 154--168.
\doi{10.1007/978-3-031-52113-3_11}. See also \ax{2307.09608v2}.

\bibitem{db2}
A. De Bonis,
Improved bounds for group testing in arbitrary hypergraphs,
in \emph{Algorithms and Complexity} (2025), 205--221.
\doi{10.1007/978-3-031-92932-8_14}. See also \ax{2404.18783v3}.

\bibitem{er}
P. Erd\H{o}s and R. Rado,
Intersection theorems for systems of sets,
\emph{Journal of the London Mathematical Society} \textbf{35}
(1960), 85--90. \doi{10.1112/jlms/s1-35.1.85}.

\bibitem{gv}
D. Gerbner and M. Vizer,
Rounds in a combinatorial search problem,
\emph{Discrete Applied Mathematics} \textbf{276} (2020), 60--68.
\doi{10.1016/j.dam.2019.11.016}. Preprint \ax{1611.10133v1}.

\bibitem{gls}
M. Gonen, M. Langberg and A. Sprintson,
Group testing on general set-systems, \ax{2202.04988v1} (2022).

\bibitem{hind}
H. Hind, M. Molloy and B. Reed,
Colouring a graph frugally, \emph{Combinatorica} \textbf{17}
(1997), 469--482. \doi{10.1007/BF01195001}.

\bibitem{im}
T.~B. Idalino and L. Moura, Cover-free families on hypergraphs and
combinatorial group testing, \emph{Journal of Combinatorial Optimization}
\textbf{51} (2026), article 55. \doi{10.1007/s10878-026-01429-0}.

\bibitem{kat}
G.~O.~H. Katona,
Finding at least one excellent element in two rounds,
\emph{Journal of Statistical Planning and Inference} \textbf{141}
(2011), 2946--2952. \doi{10.1016/j.jspi.2011.03.019}.
\href{https://real.mtak.hu/21052/}{Author manuscript, REAL 21052}.

\bibitem{molloy}
M. Molloy and B. Reed,
Asymptotically optimal frugal colouring,
\emph{Journal of Combinatorial Theory, Series B} \textbf{100}
(2010), 226--246. \doi{10.1016/j.jctb.2009.07.002}.

\bibitem{nikpey}
H. Nikpey, S. Sarkar and S. Saeedi Bidokhti, Group testing with general
correlation using hypergraphs, \ax{2412.17751v2} (2025).

\bibitem{first}
W. Wang, Finding several excellent elements in a bounded number of
rounds, \hx{2701.00727v1} (2027).

\bibitem{two}
W. Wang, The second term in bounded-round search for two excellent
elements, \hx{2701.02501v1} (2027).

\bibitem{three}
W. Wang, Three rounds of search for a fixed number of excellent elements,
\hx{2701.02553v1} (2027).
\end{thebibliography}
\end{document}